\documentclass[11pt,a4paper]{article}
\usepackage[left=26mm,right=26mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathpazo}
\usepackage{booktabs,graphicx}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\numberwithin{figure}{section}
\allowdisplaybreaks[2]
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\C}{\mathbb C}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\cont}{\operatorname{cont}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\lc}{\operatorname{lc}}
\title{An exact Mahler variational principle for integral Laurent operators}
\author{Chunqing Liu \and Chuyu Liu}
\date{}
\hypersetup{pdftitle={An exact Mahler variational principle for integral Laurent operators},pdfauthor={Chunqing Liu and Chuyu Liu}}
\begin{document}
\maketitle
\begin{abstract}
Let $F$ be a square matrix over $\Z[t,t^{-1}]$ with nonzero determinant, acting on the reference lattice of synthetic arithmetic cohomology. We determine the optimal product of residual rank and logarithmic real radius among ordinary rational approximate inverses with an exact denominator-length budget $\theta$. If $a$ is the integer content of $\det F$, the optimum is infinite below $\log a$ and equals $(m(\det F)-\theta)_+$ at every budget above that threshold. The ranks and denominator lengths are additive totals, without division by the matrix size. The proof constructs integral inverse chains for arbitrary primitive primary polynomials, including nonmonic polynomials and roots on the unit circle. A field-norm bound, extended through the lowest nonzero jet, controls all successive minima of the relevant congruence lattices. Different chain lengths, a fixed-denominator repair, and a matrix repair at the exact primary budget produce matching upper bounds on the actual reference lattice. The identical frontier is also established for classical finite windows, independently of the SAC framework. The resulting frontier depends only on the determinant and satisfies an infimal-convolution identity for products and direct sums.
\end{abstract}


\noindent\small Text licensed under CC BY 4.0.\normalsize

\section{The variational principle}

Mahler measure occurs as an arithmetic length and as an entropy in several established theories. We study a different quantitative question. When an integral operator has positive global cokernel length, how much of that length must be paid by denominators, and how much can be transferred to the real size of an approximate inverse whose residual has small rank? For one-variable integral Laurent matrices, the answer is an exact linear law with an arithmetic feasibility threshold.

The denominator-budget functional and its capacity lower bound arose in the authors' earlier investigation, which also established exact attainment for a binomial family. The present result establishes attainment for every square one-variable integral Laurent matrix with nonzero determinant. The finite constructions and all intermediate assertions needed for this extension are proved below.

The finite constructions also yield the identical frontier for rational approximate inverses on twisted finite windows. Section~\ref{finite:section} proves this classical statement without SAC inputs, using a norm-one residual completion for its lower bound. The SAC statement retains the structural inputs listed in Section~\ref{sec:framework}.

We use the rank-one reference lattice $W$, its real unit ball $C$, one distinguished axis, the full integral support ring $\mathcal A$ on that axis, and the actual limiting shift $U$ of \cite[Sections 7--9]{SACII}. The shift and its inverse are integral automorphisms. Finite matrix units on the chosen axis belong to $\mathcal A$. Thus the approximate inverses considered below may use all these matrix units; they are not restricted to Laurent polynomials in $U$.

For a matrix of size $r$, put $V=W^r$ and equip its real realization with the maximum gauge $C_V=C^r$. All ranks and lengths are additive totals: $\rk(V)=r$. The distinction between total rank and rank divided by $r$ is essential to the statement.

\begin{definition}[Denominator length and residual]\label{def:resources}
Let $F\in\Mat_r(\Z[t,t^{-1}])$ have nonzero determinant. For $g\in\Mat_r(\mathcal A\otimes_{\Z}\Q)$, set
\begin{align}
 V_g&=V\cap g_\infty^{-1}V,
 &D(g)&=\ell(V/V_g),\label{eq:denominator}\\
 s_F(g)&=\max\{\rk(1-F(U)g),\rk(1-gF(U))\}.\label{eq:residual}
\end{align}
Here $\ell$ is SAC length and $g_\infty$ is the real realization. Let $h(S:T)$ denote relative capacity in the source framework. For $\theta\ge0$, define
\begin{equation}\label{eq:functional}
 I_F(\theta)=\lim_{\varepsilon\downarrow0}\inf
 \left\{s_F(g)\log R:
 \begin{array}{l}
 g\in\Mat_r(\mathcal A\otimes\Q),\ R\ge1,\\
 D(g)\le\theta,\quad s_F(g)\le\varepsilon,\\
 h(g_\infty C_V:RC_V)\le\varepsilon
 \end{array}\right\}.
\end{equation}
The infimum of the empty set is $+\infty$. The limit exists because the feasible sets decrease with $\varepsilon$. The inequality $D(g)\le\theta$ is imposed exactly at every stage.
\end{definition}

For a nonzero Laurent polynomial $P$, we use the logarithmic Mahler measure
\begin{equation}\label{eq:mahler-definition}
 m(P)=\int_0^1\log|P(e^{2\pi ix})|\,dx.
\end{equation}
Its integer content $\cont(P)$ is the positive greatest common divisor of its coefficients. If $P=a q$ with $q$ primitive, then $m(P)=\log a+m(q)$. All logarithms in this paper are natural.

\begin{theorem}[Exact Mahler variational principle]\label{thm:main}
Let $F\in\Mat_r(\Z[t,t^{-1}])$ with $\det F\ne0$. Write
\begin{equation}\label{eq:determinant-data}
 \det F=a q,\qquad a=\cont(\det F)>0,\qquad q\text{ primitive}.
\end{equation}
Then
\begin{equation}\label{eq:flagship}
 I_F(\theta)=
 \begin{cases}
 +\infty,&0\le\theta<\log a,\\[2pt]
 \bigl(m(\det F)-\theta\bigr)_+,&\theta\ge\log a,
 \end{cases}
 \qquad x_+=\max\{x,0\}.
\end{equation}
In particular, the entire frontier depends only on $\det F$, including its integer content.
\end{theorem}

Write $A=\log a$ and $\mu=m(q)$. On its nonconstant finite interval, the theorem takes the conservation form
\begin{equation}\label{eq:conservation}
 \theta+I_F(\theta)=m(\det F)
 \qquad(A\le\theta\le A+\mu).
\end{equation}
The first $A$ units of denominator length are an unavoidable feasibility cost. Thereafter denominator length and residual-rank times logarithmic radius exchange at unit rate. The threshold uses the content of the determinant, which can be larger than the common content of the entries of $F$.

The proof has two distinct parts. The lower bounds use the global cokernel and the exact Laurent realization of \cite{SACII}. The upper bounds construct approximate inverses inside one integral coordinate decomposition of the same reference lattice. The main finite construction selects small representatives in a congruence lattice and makes all but a fixed number of input columns exact. Primary powers require control of nilpotent directions, and products require simultaneous control of several different chain lengths. These points occupy Sections~\ref{sec:primary}--\ref{sec:matrix}.

\section{Structural inputs and normalization}\label{sec:framework}

We record the results from synthetic arithmetic cohomology used in the proof. This also specifies the extent to which Theorem~\ref{thm:main} is relative to that framework.

\begin{enumerate}
\item Relative capacities compose, pull back, pass to images, and commute with exhaustive unions in the form $h(\bigcup_i S_i:T)=\sup_i h(S_i:T)$. For a discrete quotient, its length is the cost of imposing zero. In particular, $h(V:F(U)V)=\ell(V/F(U)V)$.
\item The balls $V\cap LC_V$, for $L\ge1$, exhaust $V$, and $V\cap\rho C_V=\{0\}$ for $0\le\rho<1$. A fixed real arrow has finite-radius control at every positive capacity tolerance.
\item Realized images of rational supported arrows are closed, with dimension equal to image rank. In a closed real subspace of rank $s$, shrinking a ball of radius $T$ to radius $1/2$ costs at most $s\log(1+2T)$.
\item For a rational arrow $b$, the saturated intersection $V\cap\im b_\infty$ is a lattice of rank $\rk(b)$. For a lattice $L$ and an integer $d\ge1$, one has $\ell(L/dL)=\rk(L)\log d$. Denominator length satisfies $D(g)=h(gV:V)$.
\item For $N=2^l$, there is an actual integral isomorphism $W\simeq L_N^{\oplus N}$, with $\rk(L_N)=1/N$. The coordinate maps and their inverses have jointly tame real estimates with parameter $l+O(1)$. In the maximum gauge, their logarithmic radius overhead is polynomial in the requested precision parameter. The finite-matrix estimates allow a number of entries exponential in that parameter.
\item In these coordinates, $U$ agrees with the superdiagonal nilpotent shift on all input summands except possibly the first. Joining consecutive blocks only changes the first input of each block. The maps $U$ and $U^{-1}$ are actual integral automorphisms.
\item The Mahler-length theorem and the exact Laurent-realization theorem give an exact realization of finitely generated torsion modules over $\Z[t,t^{-1}]$. Modules supported in codimension at least two contribute zero length. Height-one multiplicities contribute their arithmetic lengths: a vertical prime $(p)$ has weight $\log p$, and a primitive irreducible Laurent polynomial $f$ has weight $m(f)$. For a nonzero scalar $P$, the arrow $P(U)$ is injective, has invertible real realization, and has cokernel length $m(P)$.
\end{enumerate}

The capacity and image statements occur in Sections 2, 4, 7, and 8 of \cite{SACII}. The coordinates, shifts, Mahler-length theorem, and exact Laurent realization occur in Section 9. In the fixed source version, the last two theorems have source labels \texttt{ad:mahler} and \texttt{ad:laurent-flat}. We use the stated results as mathematical inputs; the proof introduces no additional RH or GRH assumption.

There are two useful consequences. First, a rational matrix $B$ of size $s$, acting on $s$ copies of a lattice of rank $1/N$, has denominator length
\begin{equation}\label{eq:finite-denominator}
 D(B)=\frac1N\log\bigl[\Z^s:\Z^s\cap B^{-1}\Z^s\bigr],
\end{equation}
where $B^{-1}\Z^s$ denotes a preimage, including when $B$ is singular. The index is the order of the image of $\Z^s$ in $\Q^s/\Z^s$. The formula follows from integer Smith normal form and the formula for $\ell(L/dL)$. Integral changes of coordinates preserve this length.

Second, $F(U)_\infty$ is invertible whenever $\det F\ne0$, by the scalar assertion and the polynomial adjugate identity. Hence its two residuals are conjugate:
\begin{equation}\label{eq:conjugate-residuals}
 F(U)_\infty\bigl(1-g_\infty F(U)_\infty\bigr)F(U)_\infty^{-1}
 =1-F(U)_\infty g_\infty.
\end{equation}
It is therefore enough to estimate one residual rank in the upper constructions.

\begin{lemma}[Fixed integral changes of operator]\label{lem:shift-invariance}
Let $S\in\GL_r(\mathcal A)$ be a fixed integral automorphism, with $S$ and $S^{-1}$ having finite-radius control at every positive capacity tolerance. Whenever $F(U)$ and its product with $S$ on the chosen side are both Laurent operators in Definition~\ref{def:resources}, their frontiers coincide. In particular,
\begin{equation}\label{eq:shift-invariance}
 I_{t^kF}(\theta)=I_F(\theta)\qquad(k\in\Z).
\end{equation}
\end{lemma}
\begin{proof}
For left multiplication by $S$, send $g$ to $gS^{-1}$. Its denominator length is unchanged because $S^{-1}$ preserves $V$, and its residuals are either unchanged or conjugated by $S$. If $h(S^{-1}_\infty C_V:M_\delta C_V)\le\delta$, the new radius can be taken to be $M_\delta R$, at capacity tolerance at most $\varepsilon+\delta$. For fixed $\delta$, the additional objective is at most $\varepsilon\log M_\delta$, which tends to zero with $\varepsilon$. Taking this limit before $\delta\downarrow0$ proves one inequality; the inverse transformation proves the other. Right multiplication is handled by $g\mapsto S^{-1}g$ in the same way. Apply this to $S=U^kI_r$.
\end{proof}

\section{The global length and the content obstruction}\label{sec:lower}

\begin{proposition}[Cokernel length]\label{prop:matrix-length}
For $F$ as in Theorem~\ref{thm:main},
\begin{equation}\label{eq:matrix-length}
 \ell\bigl(V/F(U)V\bigr)=m(\det F).
\end{equation}
If $a=\cont(\det F)>1$, then
\begin{equation}\label{eq:vertical-quotient}
 Q_a=V/(F(U)V+aV)\qquad\text{satisfies}\qquad \ell(Q_a)=\log a.
\end{equation}
\end{proposition}
\begin{proof}
Let $\Lambda=\Z[t,t^{-1}]$ and $T=\coker(F:\Lambda^r\to\Lambda^r)$. At every height-one prime $\mathfrak p$, the local ring $\Lambda_{\mathfrak p}$ is a discrete valuation ring. Smith normal form there identifies the length of $T_{\mathfrak p}$ with $v_{\mathfrak p}(\det F)$. The exact Laurent realization and its height-one length formula give \eqref{eq:matrix-length}.

Write $\det F=a q$ with $q$ primitive. At $(p)$ for $p\mid a$, the polynomial $q$ is a unit after localization. The nonnegative elementary-divisor exponents of $T_{(p)}$ have sum $v_p(a)$, so each is at most $v_p(a)$. Multiplication by $a$ therefore kills all of $T_{(p)}$. At every other height-one prime, $a$ is a unit. It follows that $T/aT$ has precisely the vertical multiplicities $v_p(a)$ and no other height-one contribution. Exact realization identifies its image with $Q_a$ and gives
\begin{equation}\label{eq:vertical-length-sum}
 \ell(Q_a)=\sum_{p\mid a}v_p(a)\log p=\log a.
\end{equation}
Higher-codimension contributions have zero realized length and do not alter this computation.
\end{proof}

\begin{proposition}[Capacity lower bound]\label{prop:capacity-lower}
If an integral operator on $V$ has invertible real realization and finite cokernel length $M$, then
\begin{equation}\label{eq:capacity-lower}
 I_F(\theta)\ge(M-\theta)_+.
\end{equation}
\end{proposition}
\begin{proof}
Fix $L\ge1$ and $\eta>0$. Choose $M_\eta\ge1$ with $h(F(U)_\infty C_V:M_\eta C_V)\le\eta$. For a pair $(g,R)$ feasible at tolerance $\varepsilon$, impose on $x\in V\cap LC_V$ successively that $gx$ is integral, that its radius is at most $LR$, and that $F(U)gx$ has radius at most $LM_\eta R$. These conditions cost at most $D(g)+\varepsilon+\eta$.

The vector $z=x-F(U)gx$ is now integral, belongs to the closed real image of $1-F(U)g$, and has radius at most $L(1+M_\eta R)$. Shrinking within this image to radius $1/2$ forces $z=0$. Consequently
\begin{equation}\label{eq:capacity-estimate}
 h(V\cap LC_V:F(U)V)
 \le D(g)+\varepsilon+\eta
 +s_F(g)\log\bigl(1+2L(1+M_\eta R)\bigr).
\end{equation}
For $R\ge1$, the last logarithm is at most $\log R+\log(1+2L(1+M_\eta))$. Taking the infimum and then $\varepsilon\downarrow0$ yields
\begin{equation}\label{eq:capacity-before-exhaustion}
 I_F(\theta)\ge h(V\cap LC_V:F(U)V)-\theta-\eta.
\end{equation}
Exhaustion by the lattice balls gives the supremum $M$. Let $\eta\downarrow0$ and use nonnegativity.
\end{proof}

\begin{proposition}[The exact arithmetic threshold]\label{prop:content-threshold}
Let $a=\cont(\det F)>1$. Every rational supported arrow satisfies
\begin{equation}\label{eq:content-inequality}
 D(g)\ge\bigl(1-\rk(1-F(U)g)\bigr)\log a
 \ge\bigl(1-s_F(g)\bigr)\log a.
\end{equation}
Thus $I_F(\theta)=+\infty$ for $0\le\theta<\log a$.
\end{proposition}
\begin{proof}
Put $E=1-F(U)g$ and $M_g=V\cap\im E_\infty$. Its rank is $\rk(E)$. For $x\in V_g$, both $F(U)gx$ and $Ex$ are integral, so $x\in F(U)V+M_g$. The image of $V_g$ in $Q_a$ is therefore contained in the image of $M_g$. Since $aQ_a=0$, the latter is a quotient of $M_g/aM_g$. Length monotonicity and Proposition~\ref{prop:matrix-length} give
\begin{align}
 D(g)&\ge\ell(Q_a)-\ell(M_g/aM_g)\notag\\
 &\ge\log a-\rk(E)\log a.\label{eq:threshold-proof}
\end{align}
If $\theta<\log a$, no sufficiently small residual can satisfy $D(g)\le\theta$. For $a=1$ the excluded interval is empty.
\end{proof}

Together these propositions prove every lower bound in Theorem~\ref{thm:main}. Notice that \eqref{eq:content-inequality} contains $\log a$, not $r\log a$. A matrix may have primitive entries and still have a positive threshold.

\section{Integral inverse chains for primary polynomials}\label{sec:primary}

Throughout the finite constructions, $N_n$ is the superdiagonal nilpotent shift on $\Z^n$, and $\|\cdot\|_\infty$ is the maximum row-sum norm. We use the twist
\begin{equation}\label{eq:twisted-shift}
 C_n=N_n+2e_ne_1^{\mathsf T},\qquad \det(tI-C_n)=t^n-2.
\end{equation}
The row convention is $e_1^{\mathsf T}C_n^j=e_{j+1}^{\mathsf T}$ for $0\le j<n$. Input columns are still numbered in the usual way.

\begin{lemma}[Twisted-circle bounds]\label{lem:twisted-circle}
Let $P\in\Z[t]$ be nonzero and of fixed degree. For $n>\deg P$, the matrix $P(C_n)$ is nonsingular. There are constants $B,C$, depending only on $P$, such that
\begin{align}
 \|P(C_n)^{-1}\|_\infty&\le Cn^B,\label{eq:inverse-polynomial-bound}\\
 \log|\det P(C_n)|&=n\,m(P)+O_P(1).\label{eq:resultant-asymptotic}
\end{align}
\end{lemma}
\begin{proof}
The polynomial $t^n-2$ is Eisenstein at $2$ and has degree larger than that of $P$, so it is coprime to $P$. Let $r_n=2^{1/n}$ and $D_n=\diag(1,r_n,\ldots,r_n^{n-1})$. Then $D_n^{-1}C_nD_n=r_nS_n$, where $S_n$ is a cyclic permutation matrix, and $\|D_n\|_\infty\|D_n^{-1}\|_\infty<2$.

Factor $P(t)=b\prod_i(t-\alpha_i)$. For a root off the unit circle, the distances from $\alpha_i$ to $r_n\zeta$, with $\zeta^n=1$, are bounded below for all sufficiently large $n$. For a root on the unit circle they are at least $r_n-1\ge(\log2)/n$. Fourier diagonalization of $S_n$ therefore bounds the inverse in Euclidean norm by a fixed power of $n$; changing to the maximum norm adds at most another power. This proves \eqref{eq:inverse-polynomial-bound}.

The resultant formula gives
\begin{equation}\label{eq:resultant-roots}
 |\det P(C_n)|=|b|^n\prod_i|\alpha_i^n-2|.
\end{equation}
For $|\alpha_i|>1$, the logarithm of the corresponding factor is $n\log|\alpha_i|+O(1)$; for $|\alpha_i|<1$ it is $O(1)$. For $|\alpha_i|=1$, the factor lies between $1$ and $3$. Jensen's formula gives \eqref{eq:resultant-asymptotic}. In particular, the twist avoids any small-divisor estimate for $\alpha_i^n-1$.
\end{proof}

\begin{lemma}[Generation by the first powers]\label{lem:first-powers}
Let $P\in\Z[t]$ be primitive of degree $D$, and let $n>D$. Then the finite group
\begin{equation}\label{eq:finite-polynomial-quotient}
 R_{n,P}=\Z[t]/(P,t^n-2)
 \simeq\Z^n/\Z^nP(C_n)
\end{equation}
is generated by $1,t,\ldots,t^{D-1}$, even if $P$ is nonmonic. Its order is $|\det P(C_n)|$.
\end{lemma}
\begin{proof}
The row convention identifies $\Z[t]/(t^n-2)$ with $\Z^n$ and multiplication by $P$ with the row map $P(C_n)$. This proves the group description and its order. Let $H$ be the subgroup generated by the first $D$ powers. Modulo any prime $p$, the polynomial $\overline P$ is nonzero because $P$ is primitive. The quotient $\mathbf F_p[t]/(\overline P,t^n-2)$ is generated by at most $D$ powers, so $H+pR_{n,P}=R_{n,P}$ for every prime. A nonzero finite group $R_{n,P}/H$ would have a nonzero quotient modulo some prime dividing its order. Therefore it is zero.
\end{proof}

\subsection{The irreducible congruence lattice}

Fix a primitive irreducible polynomial
\begin{equation}\label{eq:irreducible-polynomial}
 f(t)=a_0+\cdots+a_dt^d,\qquad d\ge1,
\end{equation}
and a root $\alpha$. Put $K=\Q(\alpha)$ and
\begin{equation}\label{eq:irreducible-lattice}
 L_0=\Z+\Z\alpha+\cdots+\Z\alpha^{d-1},\quad
 J_n=\ker\bigl(L_0\longrightarrow R_{n,f}\bigr),\quad
 \Delta_n=|\det f(C_n)|.
\end{equation}
The map in this formula uses the unique coefficient representative of degree less than $d$ and is a homomorphism of abelian groups. Lemma~\ref{lem:first-powers} gives $[L_0:J_n]=\Delta_n$.

\begin{lemma}[A norm bound for every nonzero congruence vector]\label{lem:field-norm}
There is a fixed positive integer $c_0$ such that
\begin{equation}\label{eq:field-norm-bound}
 |N_{K/\Q}(x)|\ge\Delta_n/c_0\qquad(0\ne x\in J_n).
\end{equation}
One may take $c_0=|a_d|^{d(d-1)/2}$.
\end{lemma}
\begin{proof}
The element $a_d\alpha$ is integral, with monic polynomial $a_d^{d-1}f(t/a_d)$. Thus $\mathcal O'=\Z[a_d\alpha]$ is an order contained in $L_0$ and
\begin{equation}\label{eq:order-index}
 [L_0:\mathcal O']=|a_d|^{d(d-1)/2}=c_0.
\end{equation}
Both $L_0$ and $J_n$ are stable under multiplication by $a_d\alpha$. Indeed, for an integer polynomial $v$ of degree below $d$, the expression $a_dtv-v_{d-1}f$ is an integer polynomial of degree below $d$. If $v$ belongs to $(f,t^n-2)$, this reduction preserves that membership. Consequently $x\mathcal O'\subset J_n\subset L_0$ for every $x\in J_n$.

Multiplication by a nonzero $x$ has absolute real determinant $|N_{K/\Q}(x)|$. Comparing covolumes yields
\begin{equation}\label{eq:field-index-chain}
 \Delta_n=[L_0:J_n]\le[L_0:x\mathcal O']
 =c_0|N_{K/\Q}(x)|.
\end{equation}
No claim that $L_0$ is a ring, or that every $x\in L_0$ is integral, is needed.
\end{proof}

\begin{lemma}[Small representatives in the irreducible quotient]\label{lem:irreducible-representatives}
Every coset in $L_0/J_n$ has a representative of coefficient height at most $C_f\Delta_n^{1/d}$, with $C_f$ independent of $n$.
\end{lemma}
\begin{proof}
Use the Minkowski embedding of $K$ and the maximum of the absolute values of its real and complex coordinates. Complex absolute values occur twice in the field norm. Lemma~\ref{lem:field-norm} implies that every nonzero vector of $J_n$ has norm at least $(\Delta_n/c_0)^{1/d}$. Its covolume is a fixed constant times $\Delta_n$.

Minkowski's second theorem, in the form of the upper bound for the product of successive minima \cite[Chapter VIII]{Cassels}, gives
\begin{equation}\label{eq:irreducible-minima}
 \lambda_1(J_n)\cdots\lambda_d(J_n)\le C\Delta_n.
\end{equation}
The lower bound for each of the first $d-1$ minima therefore implies $\lambda_d(J_n)\le C'\Delta_n^{1/d}$. Choose $d$ independent lattice vectors with this bound. Their integer span need not equal $J_n$, but it is a sublattice of $J_n$. Rounding coordinates in its centered parallelepiped gives a representative of every coset modulo $J_n$ with the required Minkowski norm. The fixed change from Minkowski coordinates to coefficient coordinates completes the proof.
\end{proof}

\subsection{Primary powers and the lowest nonzero jet}

For an integer $e\ge1$, put $D=de$ and
\begin{equation}\label{eq:primary-kernel}
 J_{n,e}=\ker\bigl(\Z[t]_{<D}\longrightarrow R_{n,f^e}\bigr),
 \qquad n>D.
\end{equation}
This lattice has index $\Delta_n^e$. Evaluate the first $e$ jets at every conjugate of $\alpha$:
\begin{equation}\label{eq:jet-embedding}
 v\longmapsto
 \left(\frac{v^{(j)}(\sigma\alpha)}{j!}\right)_{\sigma,\,0\le j<e}.
\end{equation}
With conjugate complex coordinates combined into real coordinates, this is a fixed real isomorphism of dimension $de$. Its injectivity follows from divisibility by $f^e$.

\begin{lemma}[Primary representatives]\label{lem:primary-representatives}
Every coset of $\Z[t]_{<D}/J_{n,e}$ has a representative of coefficient height at most $C_{f,e}\Delta_n^{1/d}$.
\end{lemma}
\begin{proof}
Take $0\ne v\in J_{n,e}$ and write $v=f^kw$, with $0\le k<e$ and $f\nmid w$. Gauss's lemma gives $w\in\Z[t]$. In the free abelian ring $S_n=\Z[t]/(t^n-2)$, multiplication by $f$ is injective because $f(C_n)$ is nonsingular. Cancelling $f^k$ from $v\in f^eS_n$ gives
\begin{equation}\label{eq:primary-cancellation}
 w\in(f^{e-k},t^n-2)\subset(f,t^n-2).
\end{equation}
Choose a fixed integer $M\ge1$ clearing the denominators of the remainder map modulo $f$ on polynomials of degree less than $D$. Then $r=M\operatorname{rem}_f(w)$ is an integer polynomial of degree below $d$. The polynomial $Mw-r$ is divisible by $f$ over $\Q[t]$, hence over $\Z[t]$ by primitiveness. It follows that $Mw(\alpha)\in J_n$. Since $f\nmid w$, this element is nonzero, and Lemma~\ref{lem:field-norm} gives
\begin{equation}\label{eq:primary-norm-bound}
 |N_{K/\Q}(w(\alpha))|\ge\frac{\Delta_n}{c_0M^d}.
\end{equation}

The first nonzero jet of $v$ at $\alpha$ is
\begin{equation}\label{eq:lowest-jet}
 \frac{v^{(k)}(\alpha)}{k!}=f'(\alpha)^k w(\alpha).
\end{equation}
The polynomial $f$ is separable, so $N_{K/\Q}(f'(\alpha))\ne0$. Since $k$ belongs to a fixed finite range, \eqref{eq:primary-norm-bound} implies that the maximum jet norm of every nonzero vector of $J_{n,e}$ is at least $c\Delta_n^{1/d}$.

The covolume of this lattice in jet coordinates is a fixed constant times $\Delta_n^e$. Minkowski's second theorem now gives
\begin{equation}\label{eq:primary-last-minimum}
 \lambda_{de}(J_{n,e})
 \le C\frac{\Delta_n^e}{(\Delta_n^{1/d})^{de-1}}
 =C\Delta_n^{1/d}.
\end{equation}
As in Lemma~\ref{lem:irreducible-representatives}, independent short vectors and parallelepiped rounding produce representatives with this height. The lowest-jet argument controls the nilpotent directions; a field norm on a nonreduced algebra would not provide the required lower bound.
\end{proof}

\begin{proposition}[Primary integral chains]\label{prop:primary-chain}
Let $P=f^e$ with $f$ primitive irreducible, and let $D=\deg P=de$. For every $n>D$, there is $H_n\in\Mat_n(\Z)$ such that
\begin{align}
 H_nP(C_n)e_j&=e_j\qquad(D<j\le n),\label{eq:primary-interior}\\
 H_nP(N_n)e_j&=e_j\qquad(D<j\le n),\label{eq:primary-nilpotent-interior}\\
 \log\max(1,\|H_n\|_\infty)&\le\frac{n\,m(P)}D+O_P(\log n).\label{eq:primary-height}
\end{align}
The same interior identity holds when this chain is inserted as a consecutive block in the actual coordinates of $U$.
\end{proposition}
\begin{proof}
For each $i=1,\ldots,n$, choose a representative of the class of $t^{i-1}$ of degree below $D$ and height at most $C\Delta_n^{1/d}$. Let its coefficients be the $i$th row of $V_n\in\Mat_{n\times D}(\Z)$, and put $E_D=(I_D\ 0)$. The rows of $I-V_nE_D$ belong to $\Z^nP(C_n)$, so
\begin{equation}\label{eq:primary-H-construction}
 H_n=(I-V_nE_D)P(C_n)^{-1}\in\Mat_n(\Z),
 \qquad H_nP(C_n)=I-V_nE_D.
\end{equation}
The choices of representatives need not be additive: only these $n$ classes are selected, and their selected rows define the matrix. The displayed identity gives \eqref{eq:primary-interior}. Lemma~\ref{lem:twisted-circle} and the representative bound give
\begin{equation}\label{eq:primary-height-proof}
 \log\max(1,\|H_n\|_\infty)
 \le\frac1d\log\Delta_n+O_P(\log n)
 =\frac{n\,m(P)}D+O_P(\log n).
\end{equation}

The operators $C_n$ and $N_n$ differ only on the first input. A positive power of degree at most $D$ applied to an input $e_j$ with $j>D$ never crosses that boundary. Hence $P(C_n)e_j=P(N_n)e_j$ for those inputs. The actual shift has the same property on a consecutive coordinate block. Its exceptional inputs are therefore the same first $D$ columns, rather than a second set of $D$ columns.
\end{proof}

\section{From primary chains to arbitrary primitive polynomials}\label{sec:scalar-assembly}

We first give a finite repair that removes a fixed common denominator without a leading-order rank cost. Its modulus need not be prime.

\begin{lemma}[A bounded companion avoiding prescribed primes]\label{lem:companion}
Let $P\in\Z[t]$ be primitive of degree $d$, and let $D\ge2$ be fixed. For every $N>d$, there is an integer matrix
\begin{equation}\label{eq:bounded-companion}
 C=N_N+v_Ne_1^{\mathsf T}
\end{equation}
with $\|C\|_\infty$ bounded independently of $N$, such that $P(C)$ is invertible modulo $D$. Moreover,
\begin{equation}\label{eq:polynomial-rank-change}
 \rk\bigl(P(C)-P(N_N)\bigr)\le d.
\end{equation}
Here and in the finite lemmas, rank is ordinary rational matrix rank.
\end{lemma}
\begin{proof}
For every prime $p\mid D$, let $d_p=\deg\overline P$ and choose the monic degree-$N$ polynomial
\begin{equation}\label{eq:companion-characteristic}
 Q_{N,p}(t)=t^{N-d_p}\overline P(t)/\lc(\overline P)+1
 \quad\text{over }\mathbf F_p.
\end{equation}
It is coprime to $\overline P$. The Chinese remainder theorem chooses the nonleading coefficients of a monic integer polynomial $Q_N$ in a bounded residue interval modulo $\prod_{p\mid D}p$, with $Q_N\equiv Q_{N,p}\pmod p$. Only the first $d$ nonleading positions and the constant position need be nonzero. Its companion in the convention \eqref{eq:bounded-companion} therefore has uniformly bounded row norm.

The coprimality shows that $P(C)$ is invertible modulo every $p\mid D$, hence modulo each power of $p$ dividing $D$ and finally modulo $D$. For the rank bound, use
\begin{equation}\label{eq:telescoping-rank-one}
 C^k-N_N^k=\sum_{j=0}^{k-1}C^jv_Ne_1^{\mathsf T}N_N^{k-1-j}.
\end{equation}
All images for $k\le d$ lie in the span of $v_N,Cv_N,\ldots,C^{d-1}v_N$.
\end{proof}

\begin{lemma}[Fixed-denominator integral repair]\label{lem:fixed-denominator-repair}
Fix a primitive polynomial $P$ of degree $d$ and an integer $D\ge1$. If $R\in\Mat_N(\Q)$ satisfies $DR\in\Mat_N(\Z)$, then for $N>d$ there exists $H\in\Mat_N(\Z)$ with
\begin{align}
 \rk(I-HP(N_N))&\le\rk(I-RP(N_N))+2d,\label{eq:repair-rank}\\
 \|H\|_\infty&\le C_{P,D}N(1+\|R\|_\infty).\label{eq:repair-height}
\end{align}
\end{lemma}
\begin{proof}
For $D=1$, take $H=R$. Otherwise use Lemma~\ref{lem:companion}, put $F'=P(C)$, and choose an integral lift $J$ of $(F')^{-1}\pmod D$, with each entry in a fixed residue interval. Then $\|J\|_\infty\le DN$ and $F'J\equiv I\pmod D$. Define
\begin{equation}\label{eq:integer-repair-formula}
 H=R+(I-RF')J=J+R(I-F'J).
\end{equation}
The second expression is integral. The first gives the exact identity
\begin{equation}\label{eq:integer-repair-residual}
 I-HF'=(I-RF')(I-JF').
\end{equation}
Changing $P(N_N)$ to $F'$ costs at most $d$ in rank, and changing it back after repair costs at most another $d$. This proves \eqref{eq:repair-rank}. The norms of $F'$ are uniformly bounded, so \eqref{eq:integer-repair-formula} proves \eqref{eq:repair-height}. The argument uses invertibility over $\Z/D\Z$, including its prime-power factors; no vector-space rank over a composite modulus is assumed.
\end{proof}

\begin{proposition}[Synchronized primitive approximants]\label{prop:primitive-macro}
Let $P\in\Z[t]$ be primitive and $\mu=m(P)$. For $T=2^j$ and $N=T^3$, there are integral matrices $H_{P,T}\in\Mat_N(\Z)$ such that
\begin{align}
 \log\max(1,\|H_{P,T}\|_\infty)&\le T+O_P(\log T),\label{eq:macro-height}\\
 \frac{T}{N}\rk(I-H_{P,T}P(N_N))&\le\mu+o_P(1).\label{eq:macro-rank}
\end{align}
The same choices of $T$ and $N$ can be used for any fixed finite list of primitive polynomials. If $\mu=0$, the product in \eqref{eq:macro-rank} tends to zero.
\end{proposition}
\begin{proof}
Constants $P=\pm1$ have an exact integral inverse. Otherwise factor
\begin{equation}\label{eq:primary-factorization}
 P=\pm\prod_{i=1}^s P_i,\qquad P_i=f_i^{e_i},\quad
 D_i=\deg P_i,\quad \mu_i=m(P_i),
\end{equation}
where the primitive irreducibles $f_i$ are pairwise distinct. Absorb the sign in one factor, changing the sign of its chain matrix if necessary. For each $i$, take chain length
\begin{equation}\label{eq:matched-chain-lengths}
 n_i=
 \begin{cases}
 \lfloor TD_i/\mu_i\rfloor,&\mu_i>0,\\
 T^2,&\mu_i=0.
 \end{cases}
\end{equation}
For large $T$, every positive-measure length exceeds $D_i$. Partition the $N$ coordinates separately for each $i$ into blocks of length $n_i$ and one possible shorter final block. On each block of length greater than $D_i$, use Proposition~\ref{prop:primary-chain}; on a shorter final block use zero. Denote the resulting integral matrix by $G_i$.

The interior identities, including those across the boundaries of this partition, give
\begin{align}
 \rk(I-G_iP_i(N_N))&\le D_i\lceil N/n_i\rceil+O_P(1),\label{eq:factor-rank}\\
 \log\max(1,\|G_i\|_\infty)&\le T+O_P(\log T).\label{eq:factor-height}
\end{align}
For zero-measure factors the height is only $O_P(\log T)$. The partitions may differ with $i$: all matrices still act on the same $N$ coordinates.

Since the factors $P_i$ are pairwise coprime over $\Q[t]$, choose fixed $b_i\in\Q[t]$ with
\begin{equation}\label{eq:partial-fractions}
 \sum_i b_i(t)\frac{P(t)}{P_i(t)}=1.
\end{equation}
Let $D$ clear all coefficients of the $b_i$, and define
\begin{equation}\label{eq:rational-assembly}
 R=\sum_iG_i b_i(N_N).
\end{equation}
Then $DR$ is integral and $\log\max(1,\|R\|_\infty)\le T+O_P(\log T)$. The polynomial factors on the right commute with each other, so
\begin{equation}\label{eq:partial-fraction-residual}
 I-RP(N_N)=\sum_i\bigl(I-G_iP_i(N_N)\bigr)
 b_i(N_N)\frac{P}{P_i}(N_N).
\end{equation}
This identity does not require $G_i$ to commute with the shift or with another $G_k$. It gives a sum of the individual rank bounds. Moreover,
\begin{equation}\label{eq:matched-rank-limit}
 T\sum_i\frac{D_i}{n_i}\longrightarrow\sum_i\mu_i=m(P),
 \qquad T/N\longrightarrow0.
\end{equation}
Apply Lemma~\ref{lem:fixed-denominator-repair} to $R$. Its additional rank is fixed, and its logarithmic norm overhead is $O(\log N)=O(\log T)$. This proves the proposition. For a finite list of polynomials, all constants may be enlarged simultaneously.
\end{proof}

\begin{remark}[The reason for matching heights]\label{rem:height-matching}
The logarithmic height of a direct sum or a finite sum is governed by its largest exponential scale. Thus the lengths in \eqref{eq:matched-chain-lengths} equalize $n_i\mu_i/D_i$, rather than equalizing $n_i$. The residuals then add while the common height remains $T+o(T)$. Denominator repair can destroy the original interior support, so any later passage from a finite macro block to the actual shift must charge its boundary separately. Its normalized cost is $O(1/N)$, which is harmless because $N$ is much larger than $T$.
\end{remark}

\section{Matrix attainment at the exact primary budget}\label{sec:matrix}

We now suppose that $F\in\Mat_r(\Z[t])$. Write $\det F=a q$, $A=\log a$, and $\mu=m(q)$. Let $h$ be the largest degree of its entries. Constants in this section depend on $F$ but not on $T$ or $N=T^3$.

\begin{proposition}[Endpoint construction]\label{prop:matrix-endpoint}
For $T=2^j$ and $N=T^3$, there are rational matrices $G_T\in\Mat_{rN}(\Q)$ such that
\begin{align}
 \log\bigl[\Z^{rN}:\Z^{rN}\cap G_T^{-1}\Z^{rN}\bigr]&\le N A,\label{eq:endpoint-denominator}\\
 \log\max(1,\|G_T\|_\infty)&\le T+O_F(\log T),\label{eq:endpoint-height}\\
 \frac{T}{N}\rk(I-G_TF(N_N))&\le\mu+o_F(1).\label{eq:endpoint-rank}
\end{align}
Here $F(N_N)$ means blockwise evaluation of its polynomial entries. When the $r$ components are inserted in consecutive coordinate blocks whose scalar summands have SAC rank $1/K$, the passage to the actual shift adds at most $rh/K$ to the residual rank.
\end{proposition}
\begin{proof}
Over the principal ideal domain $\Q[t]$, take a Smith factorization
\begin{equation}\label{eq:rational-smith}
 F=A_0\diag(q_1,\ldots,q_r)B_0,
 \qquad A_0,B_0\in\GL_r(\Q[t]),
\end{equation}
where each $q_i$ is a primitive integer polynomial. Rational constants are absorbed into $A_0,B_0$. Gauss's lemma gives $\prod_iq_i=\pm q$, so $\sum_i m(q_i)=\mu$. All four matrices $A_0^{\pm1},B_0^{\pm1}$ have fixed polynomial entries.

Apply Proposition~\ref{prop:primitive-macro} to every $q_i$ at the same $T,N$, and let $H_i$ be the resulting integral matrices. Put
\begin{equation}\label{eq:smith-approximation}
 R_N=B_0(N_N)^{-1}\diag(H_1,\ldots,H_r)A_0(N_N)^{-1}.
\end{equation}
There is a fixed integer $D\ge1$ such that $DR_N$ is integral for all $N$. Polynomial evaluation at $N_N$ has uniformly bounded norm, and
\begin{equation}\label{eq:smith-residual}
 I-R_NF(N_N)=B_0(N_N)^{-1}
 \diag(I-H_iq_i(N_N))B_0(N_N).
\end{equation}
Consequently $\log\max(1,\|R_N\|_\infty)\le T+O_F(\log T)$ and
\begin{equation}\label{eq:rational-matrix-rank}
 \frac{T}{N}\rk(I-R_NF(N_N))\le\mu+o_F(1).
\end{equation}

If $aD>1$, apply Lemma~\ref{lem:companion} to the primitive polynomial $q$ and modulus $aD$, obtaining a bounded companion $C=N_N+v_Ne_1^{\mathsf T}$ for which $q(C)$ is a unit modulo $aD$. If $aD=1$, use the twist \eqref{eq:twisted-shift}. In both cases $q(C)$ is nonsingular over $\Q$. Set
\begin{equation}\label{eq:matrix-evaluation-and-adjugate}
 F_0=F(C),\qquad B=(\adj F)(C),\qquad Q=\diag_r(q(C)).
\end{equation}
The matrix $B$ is the $r\times r$ polynomial adjugate evaluated blockwise, not the ordinary adjugate of the $rN\times rN$ matrix $F_0$. It has uniformly bounded norm and satisfies
\begin{equation}\label{eq:block-adjugate-identity}
 F_0B=BF_0=aQ.
\end{equation}
The rank of $F(C)-F(N_N)$ is at most $rh$, by the rank-one telescoping identity in each output component.

Choose an integer matrix $J$ lifting $q(C)^{-1}\pmod D$, with bounded entries modulo $D$; for $D=1$ take $J=0$. Define
\begin{equation}\label{eq:primary-budget-repair}
 L=\frac1a B\diag_r(J),\qquad
 G_T=L+R_N(I-F_0L)=R_N+(I-R_NF_0)L.
\end{equation}
By \eqref{eq:block-adjugate-identity}, $F_0L=\diag_r(q(C)J)$ is integral and congruent to $I$ modulo $D$. Hence $G_T-L$ is integral and the denominator lattices of $G_T$ and $L$ coincide. The right residual satisfies the exact identity
\begin{equation}\label{eq:matrix-repair-residual}
 I-G_TF_0=(I-R_NF_0)(I-LF_0).
\end{equation}
Its rank has not increased during repair. No commutation of $J$ with $F_0$ is required.

We next calculate the denominator cost. The ordinary denominator index of $B/a$ is exactly $a^N$. Indeed, for $p\mid a$, the matrix $Q$ is invertible over $\Z_p$, and
\begin{equation}\label{eq:local-denominator-matrix}
 B/a=F_0^{-1}Q.
\end{equation}
Its local denominator index therefore equals that of $F_0^{-1}$, namely $p^{v_p(\det F_0)}$. Blockwise polynomial evaluation gives
\begin{equation}\label{eq:evaluation-determinant}
 \det F_0=\det\bigl((\det F)(C)\bigr)=a^N\det q(C).
\end{equation}
One may verify this identity by triangularizing $C$ over $\C$ and taking the product of $\det F(\lambda)$ over its eigenvalues with multiplicity. Since $q(C)$ is a $p$-adic unit, the exponent is $Nv_p(a)$. At primes not dividing $a$, the matrix $B/a$ is integral. Thus its global denominator index is $a^N$.

Right multiplication by an integral matrix cannot increase a denominator index: the corresponding map into $\Q^{rN}/\Z^{rN}$ has image contained in the original image. Therefore $L=(B/a)\diag_r(J)$ has denominator index at most $a^N$, and so does $G_T$. This proves \eqref{eq:endpoint-denominator}, including the factor $N$ rather than $rN$.

Finally, $\|J\|_\infty=O_D(N)$, so $\|L\|_\infty=O_F(N)$. Formula~\eqref{eq:primary-budget-repair} gives the required height with an additional logarithmic cost $O_F(\log N)$. Changing from $F(N_N)$ to $F_0$, applying \eqref{eq:matrix-repair-residual}, and changing back costs at most $2rh$ in ordinary rank. Equations~\eqref{eq:rational-matrix-rank} and $T/N\to0$ prove \eqref{eq:endpoint-rank}.

For a consecutive block in the actual coordinate system, $F(U)-F(N_N)$ is supported on at most the first $h$ input positions in each of the $r$ components. Multiplication by $G_T$ cannot increase that rank. If each scalar coordinate has SAC rank $1/K$, the additional actual-boundary rank is therefore at most $rh/K$.
\end{proof}

The exact denominator repair in \eqref{eq:primary-budget-repair} is stronger than dividing an integral approximant by $a$. Such division would give the coarser cost $r\log a$. The adjugate and the local unit $q(C)$ retain the distribution of the primary elementary divisors and pay only their total length $\log a$.

\section{Attaining every closed budget on the actual lattice}\label{sec:budgets}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:shift-invariance}, multiply $F$ by a Laurent monomial and assume it is polynomial. This changes neither the content nor the Mahler measure of its determinant. The lower bounds were proved in Section~\ref{sec:lower}. Fix $\theta\ge A=\log a$.

The endpoint matrices of Proposition~\ref{prop:matrix-endpoint}, transported through the actual integral coordinate isomorphism, already give $I_F(A)\le\mu$. More explicitly, their normalized residual is at most $(\mu+o(1))/T$, their logarithmic norm is at most $T+O(\log T)$, and their denominator length is at most $A$. The actual-boundary correction is $O_F(1/N)$. The coordinate maps contribute only a polynomial in $j=\log_2T$ to the logarithmic radius at a capacity tolerance tending to zero. If $\mu=0$, their objective tends to zero, which proves the theorem for all $\theta\ge A$. We therefore assume $\mu>0$.

For long rational blocks, use $C_m=N_m+2e_me_1^{\mathsf T}$ and
\begin{equation}\label{eq:long-rational-block}
 Q_m=F(C_m)^{-1},\qquad
 \lambda_m=\frac1m\log|\det q(C_m)|.
\end{equation}
For $m>\deg\det F$, this inverse exists. The polynomial adjugate and Lemma~\ref{lem:twisted-circle} imply $\log\max(1,\|Q_m\|_\infty)=O_F(\log m)$. Its ordinary denominator index is
\begin{equation}\label{eq:rational-exact-cost}
 |\det F(C_m)|=a^m|\det q(C_m)|,
 \qquad\lambda_m=\mu+O_F(m^{-1}).
\end{equation}
The actual right residual of one such block has SAC rank at most $rh$ times the rank of one scalar coordinate, because only its first $h$ inputs in each component can cross the boundary.

Take the three scales and ambient coordinate count
\begin{equation}\label{eq:three-scales}
 T=2^j,\qquad N=T^3,\qquad m=T^6,\qquad K=T^9.
\end{equation}
For all sufficiently large $j$, $\lambda_m>0$. Define
\begin{equation}\label{eq:finite-budget-rounding}
 \widehat\alpha_j=\min\left\{1,\frac{\theta-A}{\lambda_m}\right\},
 \quad k_j=\lfloor T^3\widehat\alpha_j\rfloor,
 \quad\alpha_j=\frac{k_jm}{K}=\frac{k_j}{T^3}.
\end{equation}
Then
\begin{equation}\label{eq:alpha-limit}
 A+\alpha_j\lambda_m\le\theta,
 \qquad\alpha_j\longrightarrow
 \alpha=\min\left\{1,\frac{\theta-A}{\mu}\right\}.
\end{equation}
The actual value $\lambda_m$, rather than its limit $\mu$, is used in \eqref{eq:finite-budget-rounding}. This is necessary even at $\theta=A+\mu$, because $\lambda_m$ may be larger than $\mu$.

In each of the $r$ components of the actual decomposition $W\simeq L_K^{\oplus K}$, partition the same $K$ scalar coordinates into $k_j$ consecutive blocks of length $m$ and
\begin{equation}\label{eq:number-short-blocks}
 b_j=(K-k_jm)/N
\end{equation}
blocks of length $N$. This is an integer. Use $Q_m$ on each long block and $G_T$ from Proposition~\ref{prop:matrix-endpoint} on each short block, coupling the $r$ components as prescribed by those matrices. Transport the resulting rational block matrix by the integral coordinate isomorphism and call the arrow $g_j$. Each finite stage has a common ordinary integer denominator and belongs to $\Mat_r(\mathcal A\otimes\Q)$.

\emph{Exact denominator length.} Every scalar coordinate has rank $1/K$, including all $r$ components. Equations~\eqref{eq:endpoint-denominator} and \eqref{eq:rational-exact-cost} give
\begin{equation}\label{eq:exact-mixed-budget}
 D(g_j)\le(1-\alpha_j)A+\alpha_j(A+\lambda_m)
 =A+\alpha_j\lambda_m\le\theta.
\end{equation}
This is an inequality at every finite stage, not just a limiting budget.

\emph{Residual rank.} Include the actual-boundary correction in a number $\rho_T$ with $T\rho_T\le\mu+o(1)$, so that each short block on coordinates of rank $1/K$ has right residual rank at most $N\rho_T/K$. The long-block bound and \eqref{eq:conjugate-residuals} give
\begin{equation}\label{eq:mixed-matrix-residual}
 s_F(g_j)\le(1-\alpha_j)\rho_T+\frac{\alpha_jrh}{m}.
\end{equation}
In particular, $s_F(g_j)\to0$.

\emph{Real radius.} The finite block matrix has logarithmic norm at most $T+O_F(\log T)$. The coordinate level is $\log_2K=9j$, so its coordinate maps have tame parameter $9j+O(1)$. Request their estimates at precision $9j+j+O_F(1)$, increasing it by a fixed polynomial if needed for the finite-matrix bounds. The capacity errors can be made to tend to zero, while the logarithmic radius overhead is a fixed polynomial $P_F(j)$. Thus there exist $R_j\ge1$ and $\delta_j\downarrow0$ such that
\begin{equation}\label{eq:actual-radius}
 h(g_{j,\infty}C_V:R_jC_V)\le\delta_j,
 \qquad \log R_j\le T+O_F(\log T)+P_F(j)=T+o(T).
\end{equation}
The large coefficients in $G_T$ are explicitly charged to the radius. Only the coordinate maps are asserted to have the stated tame parameter.

Combining the three estimates and $T/m\to0$ gives
\begin{equation}\label{eq:final-upper-bound}
 \limsup_{j\to\infty}s_F(g_j)\log R_j
 \le(1-\alpha)\mu=(A+\mu-\theta)_+.
\end{equation}
For every positive tolerance, all sufficiently late stages satisfy the residual and capacity requirements as well as the exact denominator budget. Hence \eqref{eq:final-upper-bound} bounds the monotone limit in Definition~\ref{def:resources}. Together with the lower bounds, it proves the theorem.
\end{proof}

\section{The same principle for classical finite windows}\label{finite:section}

The finite constructions also give a classical form of the same variational principle, formulated entirely in terms of rational matrices and integer lattices. Its lower bound uses a completion of a singular approximate inverse by a matrix of norm at most one. This avoids any auxiliary condition relating the residual rank to the logarithm of the window size.

For a rational square matrix $H$ of size $m$, write
\begin{equation}\label{finite:denominator}
 L_H=\Z^m\cap H^{-1}\Z^m,
 \qquad d(H)=\log[\Z^m:L_H],
\end{equation}
where $H^{-1}\Z^m$ denotes a preimage even when $H$ is singular. Equivalently, $\exp d(H)$ is the order of the image of $H\Z^m$ in $\Q^m/\Z^m$. All norms in this section are maximum row-sum norms, and all ranks are ordinary rational matrix ranks unless normalized explicitly.

\begin{lemma}[Completion with norm at most one]\label{finite:completion}
Let $B\in\Mat_m(\Z)$ be nonsingular and $H\in\Mat_m(\Q)$. Put $E=I-HB$ and $k=\rk E$. There is an integral matrix $K$ with $\|K\|_\infty\le1$ such that $H'=H+EK$ is nonsingular and $d(H')\le d(H)$. Consequently
\begin{equation}\label{finite:lower-inequality}
 \log|\det B|
 \le d(H)+k\log\bigl(1+(1+\|H\|_\infty\|B\|_\infty)
 (1+\|B\|_\infty)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Since $I=HB+E$, the columns of $H$ and $E$ together span $\Q^m$. Choose columns of $H$, indexed by $J$, forming a basis of $\im H$, and complete them to a basis of $\Q^m$ with columns of $E$, indexed by a set $I_0$. Choose a bijection $\iota:\{1,\ldots,m\}\setminus J\to I_0$ and set
\begin{equation}\label{finite:partial-permutation}
 K=\sum_{j\notin J}e_{\iota(j)}e_j^{\mathsf T}.
\end{equation}
This matrix has at most one nonzero entry in each row and each column, and its nonzero entries are one, so $\|K\|_\infty\le1$. For $j\in J$, column $j$ of $H+EK$ is the selected column of $H$. For $j\notin J$, it is $H e_j+E e_{\iota(j)}$. Every $H e_j$ is in the span of the selected $H$-columns. Subtracting the corresponding linear combinations therefore transforms these columns into the chosen basis of $\Q^m$. Thus $H'=H+EK$ is nonsingular.

The identity
\begin{equation}\label{finite:completion-denominator}
 H'=H+EK=H(I-BK)+K
\end{equation}
shows that the image of $H'\Z^m$ in $\Q^m/\Z^m$ is contained in the image of $H\Z^m$. Hence $d(H')\le d(H)$. Since $H'$ is nonsingular, the lattice $H'L_{H'}$ is a full-rank sublattice of $\Z^m$. Its covolume is a positive integer, so
\begin{equation}\label{finite:completion-determinant}
 |\det H'|\exp d(H')\ge1.
\end{equation}
On the other hand,
\begin{equation}\label{finite:completion-residual}
 H'B=I+E(KB-I).
\end{equation}
The perturbation on the right has rank at most $k$ and norm at most $(1+\|H\|_\infty\|B\|_\infty)(1+\|B\|_\infty)$. It has at most $k$ nonzero eigenvalues, counted with algebraic multiplicity. The modulus of each eigenvalue is bounded by its norm, and therefore
\begin{equation}\label{finite:completion-product-bound}
 |\det(H'B)|\le
 \bigl(1+(1+\|H\|_\infty\|B\|_\infty)
 (1+\|B\|_\infty)\bigr)^k.
\end{equation}
Combining this with \eqref{finite:completion-determinant} proves \eqref{finite:lower-inequality}.
\end{proof}

\begin{corollary}[A dimension-independent loss]\label{finite:uniform-lower}
For every $C\ge1$, put $c_C=\log(1+(1+C)^2)$. Under the hypotheses of Lemma~\ref{finite:completion}, if $\|B\|_\infty\le C$, then
\begin{equation}\label{finite:uniform-inequality}
 d(H)+k\log\max(1,\|H\|_\infty)
 \ge\log|\det B|-c_Ck.
\end{equation}
The constant is independent of the matrix size.
\end{corollary}
\begin{proof}
With $R=\max(1,\|H\|_\infty)$, the expression inside the logarithm in \eqref{finite:lower-inequality} is at most $R(1+(1+C)^2)$.
\end{proof}

For $F\in\Mat_r(\Z[t,t^{-1}])$ with nonzero determinant, use the twisted shifts $C_n$ of \eqref{eq:twisted-shift} and put $F_n=F(C_n)$. Since $C_n$ is nonsingular, every Laurent polynomial can be evaluated at $C_n$. The matrices $F_n$ are nonsingular for all sufficiently large $n$, by applying Lemma~\ref{lem:twisted-circle} after clearing a Laurent monomial from $\det F$.

\begin{definition}[Finite-window frontier]\label{finite:definition}
For $H\in\Mat_{rn}(\Q)$, put
\begin{equation}\label{finite:resources}
 D_n(H)=\frac{d(H)}n,
 \qquad s_n(H)=\frac1n\rk(I-HF_n).
\end{equation}
For sufficiently large $n$, the two residual ranks $\rk(I-HF_n)$ and $\rk(I-F_nH)$ agree. A sequence $(n_j,H_j)$ is admissible at budget $\theta$ if
\begin{equation}\label{finite:admissibility}
 \begin{gathered}
 n_j\longrightarrow\infty,\qquad H_j\in\Mat_{rn_j}(\Q),\\
 D_{n_j}(H_j)\le\theta\ \text{for every }j,\qquad
 s_{n_j}(H_j)\longrightarrow0.
 \end{gathered}
\end{equation}
Define
\begin{equation}\label{finite:functional}
 \mathfrak I_F(\theta)=
 \inf_{(n_j,H_j)\,\mathrm{admissible}}
 \liminf_{j\to\infty}s_{n_j}(H_j)\log\max(1,\|H_j\|_\infty).
\end{equation}
The infimum of the empty set is $+\infty$. The normalization is $1/n$, without division by the matrix size $r$.
\end{definition}

\begin{theorem}[Classical finite-window form]\label{finite:main}
Write $\det F=a q$, where $a=\cont(\det F)>0$ and $q$ is primitive. Then
\begin{equation}\label{finite:flagship}
 \mathfrak I_F(\theta)=
 \begin{cases}
 +\infty,&0\le\theta<\log a,\\[2pt]
 \bigl(m(\det F)-\theta\bigr)_+,&\theta\ge\log a.
 \end{cases}
\end{equation}
This statement and its proof use only classical finite-dimensional linear algebra, integer lattices, and the finite constructions of Sections~\ref{sec:primary}--\ref{sec:matrix}.
\end{theorem}

\subsection{Lower bounds for polynomial matrices}

Suppose first that $F$ is polynomial. The norms $\|F(C_n)\|_\infty$ are uniformly bounded, because $\|C_n\|_\infty\le2$ and the degree and coefficients of $F$ are fixed. The blockwise determinant identity \eqref{eq:evaluation-determinant} and Lemma~\ref{lem:twisted-circle} give
\begin{equation}\label{finite:determinant-limit}
 \frac1n\log|\det F(C_n)|\longrightarrow m(\det F).
\end{equation}
Applying Corollary~\ref{finite:uniform-lower} and dividing by $n$ yields, for a constant $c_F$ independent of $n,H$,
\begin{equation}\label{finite:polynomial-lower}
 D_n(H)+s_n(H)\log\max(1,\|H\|_\infty)
 \ge\frac1n\log|\det F(C_n)|-c_Fs_n(H).
\end{equation}
Every admissible sequence in \eqref{finite:functional} therefore has limiting lower cost at least $(m(\det F)-\theta)_+$. In particular, no additional hypothesis such as $s_n(H)\log n\to0$ is required.

\begin{lemma}[Finite arithmetic threshold]\label{finite:content-threshold}
Let $F\in\Mat_r(\Z[t])$, $a=\cont(\det F)>1$, $A=\log a$, and $h=\max_{i,j}\deg F_{ij}$. For all sufficiently large $n$ and every rational matrix $H$ of size $rn$,
\begin{equation}\label{finite:content-inequality}
 D_n(H)\ge A-A s_n(H)-\frac{rhA}{n}.
\end{equation}
Consequently no admissible sequence exists when $\theta<A$.
\end{lemma}
\begin{proof}
Write $\det F=a q$. Lemma~\ref{lem:companion} supplies a bounded integral companion $C'_n=N_n+v_ne_1^{\mathsf T}$ such that $q(C'_n)$ is invertible modulo $a$. Let $F'_n=F(C'_n)$. The polynomial adjugate identity implies
\begin{equation}\label{finite:local-annihilation}
 a(F'_n)^{-1}=(\adj F)(C'_n)\diag_r(q(C'_n)^{-1}).
\end{equation}
For every prime $p\mid a$, the right-hand side is integral over $\Z_p$. Therefore $a$ kills the $p$-primary part of $\coker F'_n$. Its order is $p^{nv_p(a)}$, because
\begin{equation}\label{finite:companion-determinant}
 \det F'_n=a^n\det q(C'_n),
 \qquad p\nmid\det q(C'_n).
\end{equation}
It follows that
\begin{equation}\label{finite:companion-content-order}
 \left|\Z^{rn}/(F'_n\Z^{rn}+a\Z^{rn})\right|=a^n.
\end{equation}

The two companions $C_n$ and $C'_n$ differ only on the first input. The telescoping identity \eqref{eq:telescoping-rank-one} therefore gives $\rk(F_n-F'_n)\le rh$. Its integer image is free of rank at most $rh$, so its image modulo $a$ has order at most $a^{rh}$. The two quotients modulo $a$ map onto the common quotient obtained by adding both matrix images. The kernel of the map from the quotient in \eqref{finite:companion-content-order} is a quotient of that difference image. Thus
\begin{equation}\label{finite:content-quotient-bound}
 \begin{gathered}
 Q_{a,n}=\Z^{rn}/(F_n\Z^{rn}+a\Z^{rn}),\\
 \log|Q_{a,n}|\ge(n-rh)A.
 \end{gathered}
\end{equation}

Put $E=I-F_nH$ and $L_E=\Z^{rn}\cap\im_{\Q}E$. This is a free lattice of rank $\rk E=ns_n(H)$. For $x\in L_H$, the decomposition $x=F_nHx+Ex$ gives $x\in F_n\Z^{rn}+L_E$. The image of $L_H$ in $Q_{a,n}$ is therefore contained in the image of $L_E$, whose order is at most $a^{\rk E}$ because it is a quotient of $L_E/aL_E$. Consequently
\begin{equation}\label{finite:threshold-index-bound}
 d(H)\ge\log|Q_{a,n}|-\rk(E)\log a
 \ge(n-rh)A-ns_n(H)A.
\end{equation}
Divide by $n$. If an admissible sequence had $\theta<A$, the right-hand side of \eqref{finite:content-inequality} would converge to $A$, a contradiction.
\end{proof}

\subsection{Attainment and exact-budget Laurent reduction}

\begin{proof}[Proof of Theorem~\ref{finite:main}]
For polynomial $F$, the lower cost and infeasibility below $A=\log a$ have just been proved. Let $h$ be the largest degree of an entry of $F$, set $\mu=m(q)$, and fix $\theta\ge A$. The finite part of Proposition~\ref{prop:matrix-endpoint} gives, for $T=2^j$ and $N=T^3$, rational matrices $G_T$ with
\begin{align}
 d(G_T)&\le NA,\label{finite:macro-denominator}\\
 \log\max(1,\|G_T\|_\infty)&\le T+O_F(\log T),\label{finite:macro-height}\\
 \rho_T:=\frac1N\rk(I-G_TF(N_N))&\le\frac{\mu+o_F(1)}T.\label{finite:macro-residual}
\end{align}
These statements precede the transfer to the SAC lattice and concern only finite rational matrices. If $\mu=0$, take $H_j=G_T$ on a window of size $n_j=N$. Replacing $F(N_N)$ by $F(C_N)$ adds at most $rh$ to the ordinary residual rank. Equations~\eqref{finite:macro-denominator}--\eqref{finite:macro-residual} then give an admissible sequence of cost zero. This proves all budgets $\theta\ge A$ in that case.

Assume $\mu>0$. For a long block use $Q_m=F(C_m)^{-1}$, with
\begin{equation}\label{finite:long-block-cost}
 d(Q_m)=mA+\log|\det q(C_m)|,
 \qquad\lambda_m=\frac1m\log|\det q(C_m)|\longrightarrow\mu.
\end{equation}
Lemma~\ref{lem:twisted-circle} and the polynomial adjugate give $\log\max(1,\|Q_m\|_\infty)=O_F(\log m)$. Let
\begin{equation}\label{finite:scales}
 T=2^j,\qquad N=T^3,\qquad m=T^6,\qquad K=T^9.
\end{equation}
For all sufficiently large $j$, $\lambda_m>0$. Set
\begin{equation}\label{finite:rounding}
 k_j=\left\lfloor\frac Km\min\left\{1,\frac{\theta-A}{\lambda_m}\right\}\right\rfloor,
 \qquad\alpha_j=\frac{k_jm}K,
 \qquad b_j=\frac{K-k_jm}N.
\end{equation}
Both $k_j$ and $b_j$ are nonnegative integers. The rounded fractions satisfy
\begin{equation}\label{finite:rounding-properties}
 A+\alpha_j\lambda_m\le\theta,
 \qquad\alpha_j\longrightarrow
 \alpha=\min\left\{1,\frac{\theta-A}{\mu}\right\}.
\end{equation}

Partition the same $K$ positions in each of the $r$ components into $k_j$ long blocks and $b_j$ short blocks. On each long block use $Q_m$, and on each short block use $G_T$. After grouping corresponding positions in the $r$ components by a simultaneous permutation, this defines a block diagonal rational matrix $H_j$ of size $rK$. Additivity of logarithmic denominator index gives the exact bound
\begin{equation}\label{finite:exact-upper-budget}
 D_K(H_j)\le(1-\alpha_j)A+\alpha_j(A+\lambda_m)
 =A+\alpha_j\lambda_m\le\theta.
\end{equation}

Let $B_j$ be the comparison operator that is $F(C_m)$ on each long block and $F(N_N)$ on each short block. The residual $I-H_jB_j$ vanishes on the long blocks and has rank at most $b_jN\rho_T$ on the short blocks. The outer shift $C_K$ and the block shifts agree on every input except the first position of each block. For a polynomial of degree at most $h$, their evaluations therefore agree outside the first $h$ inputs of each block and each component. It follows that
\begin{equation}\label{finite:block-boundary-rank}
 \rk(F(C_K)-B_j)\le rh(k_j+b_j).
\end{equation}
Consequently
\begin{equation}\label{finite:mixed-residual}
 s_K(H_j)\le(1-\alpha_j)\left(\rho_T+\frac{rh}N\right)
 +\frac{\alpha_jrh}m.
\end{equation}
The maximum norm of a block diagonal matrix is the maximum of its block norms, so
\begin{equation}\label{finite:mixed-height}
 \log\max(1,\|H_j\|_\infty)\le T+O_F(\log T).
\end{equation}
The residual tends to zero, and $T/N,T/m\to0$. Combining \eqref{finite:macro-residual} and \eqref{finite:mixed-residual}--\eqref{finite:mixed-height} proves
\begin{equation}\label{finite:polynomial-upper}
 \limsup_{j\to\infty}s_K(H_j)\log\max(1,\|H_j\|_\infty)
 \le(1-\alpha)\mu=(A+\mu-\theta)_+.
\end{equation}
This completes the polynomial case. The use of the finite value $\lambda_m$ in \eqref{finite:rounding} preserves the closed budget at both endpoints as well as in the interior.

Now let $F$ be Laurent. Choose an integer $k\ge0$ such that $P(t)=t^kF(t)$ is polynomial, and put
\begin{equation}\label{finite:laurent-shift}
 S_n=\diag_r(C_n^k),\qquad P_n=P(C_n)=S_nF_n.
\end{equation}
The determinant of $P$ has the same content and Mahler measure as that of $F$. The matrices $S_n$ are integral and satisfy
\begin{equation}\label{finite:laurent-shift-cost}
 \|S_n\|_\infty\le2^k,\qquad
 \|S_n^{-1}\|_\infty\le1,\qquad
 d(S_n^{-1})=r k\log2.
\end{equation}
The last equality follows from $|\det C_n|=2$.

Given a polynomial candidate $H$, set $G=HS_n$. Then
\begin{equation}\label{finite:laurent-upper-transfer}
 \begin{gathered}
 GF_n=HP_n,\qquad d(G)\le d(H),\\
 \log\max(1,\|G\|_\infty)
 \le\log\max(1,\|H\|_\infty)+k\log2.
 \end{gathered}
\end{equation}
The denominator inequality follows because precomposition by an integral matrix cannot increase the image in $\Q^{rn}/\Z^{rn}$. Thus the polynomial upper sequences transfer to $F$ without increasing any finite-stage denominator budget. The additional objective is at most $k\log2$ times the normalized residual, and tends to zero.

For the converse lower bounds, start with a Laurent candidate $G$ and put $H=GS_n^{-1}$. Then $HP_n=GF_n$ and $\|H\|_\infty\le\|G\|_\infty$. Moreover $S_nL_G\subseteq L_H$, so
\begin{equation}\label{finite:laurent-lower-denominator}
 d(H)\le d(G)+r k\log2.
\end{equation}
Apply the finite polynomial inequality \eqref{finite:polynomial-lower} to $H$. If $s_n^F(G)=n^{-1}\rk(I-GF_n)$, this gives
\begin{equation}\label{finite:laurent-lower-cost}
 \begin{aligned}
 &D_n(G)+s_n^F(G)\log\max(1,\|G\|_\infty)\\
 &\qquad\ge\frac1n\log|\det P_n|-c_Ps_n^F(G)-\frac{r k\log2}{n}.
 \end{aligned}
\end{equation}
When $a>1$, let $h_P$ be the largest entry degree of $P$. The threshold inequality \eqref{finite:content-inequality} gives
\begin{equation}\label{finite:laurent-threshold}
 D_n(G)\ge A-A s_n^F(G)
 -\frac{r h_P A+r k\log2}{n}.
\end{equation}
Taking limits proves the required lower cost and excludes $\theta<A$; for $a=1$ this excluded interval is empty. These estimates use the polynomial inequalities directly; they do not relax a closed budget in the definition of either frontier. The Laurent case follows.
\end{proof}

Under the SAC structural inputs of Section~\ref{sec:framework}, Theorems~\ref{thm:main} and \ref{finite:main} give the same numerical frontier. Their feasible spaces are different. The finite upper constructions transport through the actual integral coordinate isomorphisms and their real capacity bounds. The lower bound for all rational supported SAC arrows continues to use the independent capacity argument of Proposition~\ref{prop:capacity-lower}; no identification of every such arrow with a finite matrix is required.

\section{Consequences and exact examples}\label{sec:consequences}

\begin{corollary}[Two thresholds recover the two contributions]\label{cor:thresholds}
For $F$ as in Theorem~\ref{thm:main}, define
\begin{equation}\label{eq:threshold-definitions}
 \theta_{\mathrm{fin}}=\inf\{\theta\ge0:I_F(\theta)<\infty\},
 \qquad
 \theta_0=\inf\{\theta\ge0:I_F(\theta)=0\}.
\end{equation}
Then
\begin{equation}\label{eq:threshold-values}
 \theta_{\mathrm{fin}}=\log\cont(\det F),\qquad
 \theta_0=m(\det F),\qquad
 \theta_0-\theta_{\mathrm{fin}}=m(q).
\end{equation}
Thus the variational problem recovers both the vertical height-one length and the primitive Mahler contribution of the realized cokernel.
\end{corollary}
\begin{proof}
The equalities follow from \eqref{eq:flagship}. Their interpretations follow from Proposition~\ref{prop:matrix-length} and the exact Laurent-realization length formula.
\end{proof}

For primitive scalar $P$ with $m(P)>0$, the source framework makes the cokernel invisible in local realizations and finite reductions, while Theorem~\ref{thm:main} gives $I_P(0)=m(P)>0$. Thus an integral global inverse is impossible, and every sequence of integral approximate inverses with vanishing residual must pay this positive asymptotic residual-radius cost. This recovers the global obstruction quantitatively rather than merely detecting that the cokernel is nonzero.

\begin{corollary}[Product and direct-sum law]\label{cor:infimal-convolution}
Let $F_1,F_2$ be square integral Laurent matrices with nonzero determinants, using total rank and total denominator length. Then
\begin{equation}\label{eq:infimal-convolution}
 I_{F_1\oplus F_2}(\theta)
 =\inf_{\substack{\theta_1,\theta_2\ge0\\\theta_1+\theta_2=\theta}}
 \bigl(I_{F_1}(\theta_1)+I_{F_2}(\theta_2)\bigr).
\end{equation}
If $F_1,F_2$ have the same size, the same quantity equals $I_{F_1F_2}(\theta)$.
\end{corollary}
\begin{proof}
Write $\det F_i=a_iq_i$, $A_i=\log a_i$, and $\mu_i=m(q_i)$. Gauss's lemma and multiplicativity of the determinant give content $a_1a_2$ and Mahler measure $A_1+A_2+\mu_1+\mu_2$ for both the product and the direct sum. Below $A_1+A_2$, every budget split has an infinite summand. Above it, put $\theta_i=A_i+x_i$. The required identity is the elementary optimization
\begin{equation}\label{eq:positive-part-convolution}
 \inf_{\substack{x_1,x_2\ge0\\x_1+x_2=x}}
 \bigl((\mu_1-x_1)_++(\mu_2-x_2)_+\bigr)
 =(\mu_1+\mu_2-x)_+.
\end{equation}
Theorem~\ref{thm:main} then proves the claim. This argument derives the product law from attained frontiers; it does not assume that two independently constructed approximate inverses have compatible error supports.
\end{proof}

\begin{example}[Two different expanding factors]\label{ex:two-factors}
For $P(t)=(2-t)(5-t)$,
\begin{equation}\label{eq:two-factor-answer}
 I_P(\theta)=(\log10-\theta)_+\qquad(\theta\ge0).
\end{equation}
In particular $I_P(0)=\log10$. The partial-fraction identity is
\begin{equation}\label{eq:two-factor-bezout}
 \frac1{(2-t)(5-t)}=\frac1{3(2-t)}-\frac1{3(5-t)}.
\end{equation}
At common logarithmic height $T$, take chain lengths $n_2\sim T/\log2$ and $n_5\sim T/\log5$. The combined residual density is
\begin{equation}\label{eq:two-factor-matching}
 \frac1{n_2}+\frac1{n_5}\sim\frac{\log10}{T}.
\end{equation}
The denominator $3$ in \eqref{eq:two-factor-bezout} is removed by Lemma~\ref{lem:fixed-denominator-repair}. It costs only bounded extra rank on the much larger macro block. Equal chain lengths would instead produce the coarser leading estimate $2\log5$; matching their heights removes that loss.
\end{example}

\begin{example}[A nonmonic polynomial with unit-circle roots]\label{ex:unit-circle}
Let $P(t)=2t^2+t+2$. Its roots are $(-1\pm i\sqrt{15})/4$, both of absolute value one, and $P$ is primitive. Thus
\begin{equation}\label{eq:unit-circle-frontier}
 m(P)=\log2,\qquad I_P(\theta)=(\log2-\theta)_+.
\end{equation}
This positive integral-attainment cost is not contributed by expanding roots. The nonmonic congruence lattice is essential. Exact resultant calculations give
\begin{equation}\label{eq:unit-circle-exact-determinants}
 |\det P(C_8)|=1726,\qquad |\det P(C_{16})|=490366.
\end{equation}
Both exceed $2^m$ at the indicated value of $m$. Consequently the finite rational-block cost $m^{-1}\log|\det P(C_m)|$ exceeds its limit $\log2$. Rounding a block fraction using only that limit would violate a closed budget. Formula~\eqref{eq:finite-budget-rounding} uses the exact determinants and avoids this error.
\end{example}

\begin{example}[A determinant threshold with primitive entries]\label{ex:matrix}
Let $P(t)=t^2-t-1$, $\varphi=(1+\sqrt5)/2$, and
\begin{equation}\label{eq:matrix-example}
 F(t)=\begin{pmatrix}2&t\\0&P(t)\end{pmatrix}.
\end{equation}
The entries have common content one, but $\det F=2P$ has content two and Mahler measure $\log(2\varphi)$. Hence
\begin{equation}\label{eq:matrix-example-frontier}
 I_F(\theta)=
 \begin{cases}
 +\infty,&0\le\theta<\log2,\\
 (\log(2\varphi)-\theta)_+,&\theta\ge\log2.
 \end{cases}
\end{equation}
The feasibility threshold, equivalently the endpoint denominator budget, is exactly $\log2$, despite the matrix having two components. A repair that paid $2\log2$ would miss the theorem.
\end{example}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.86\textwidth]{matrix-frontier.pdf}
\caption{The exact frontier for the matrix in Example~\ref{ex:matrix}. Budgets below $\log2$ are infeasible in the small-residual limit. The finite branch starts at the included point $(\log2,\log\varphi)$, reaches zero at the included point $(\log(2\varphi),0)$, and remains zero for all larger budgets.}
\label{fig:frontier}
\end{figure}

\begin{example}[Distinct Smith data with the same frontier]\label{ex:smith}
For the same primitive polynomial $P=t^2-t-1$, the matrices
\begin{equation}\label{eq:different-smith-matrices}
 F_1=\diag(P,P),\qquad F_2=\diag(1,P^2)
\end{equation}
have different Smith invariant factors over $\Q[t]$, namely $(P,P)$ and $(1,P^2)$. They nevertheless have identical determinants and frontiers:
\begin{equation}\label{eq:same-frontier-different-smith}
 I_{F_1}(\theta)=I_{F_2}(\theta)=(2\log\varphi-\theta)_+.
\end{equation}
The variational invariant therefore forgets some module structure while retaining its exact determinant length. The primary-power construction explains why repeated factors do not introduce an additional penalty.
\end{example}

All finite identities used in these constructions admit exact verification. One can form $C_n$, calculate the integer matrix $P(C_n)$ and its row cokernel, and choose representatives for the first $n$ powers in the finite quotient. Substitution in \eqref{eq:primary-H-construction} checks integrality and the interior identities over $\Z$. The repairs \eqref{eq:integer-repair-formula} and \eqref{eq:primary-budget-repair} are exact matrix identities, while finite denominator indices are computed by integer Smith normal form. The general theorem rests on the preceding proofs; these finite calculations provide reproducible checks of the constructions and their normalizations.

\section{Relation to existing results and further questions}\label{sec:comparison}

Lind, Schmidt, and Ward identify Mahler measure with entropy for principal algebraic actions in the setting of commuting automorphisms of compact groups \cite{LSW}. Deninger develops the relation between entropy and Fuglede--Kadison determinants for amenable group actions \cite{Deninger}. Li proves an entropy--determinant formula under a von Neumann invertibility hypothesis and establishes addition formulas \cite{Li}. Li and Thom extend the relation among entropy, determinants, and $L^2$-torsion and develop determinant approximation results \cite{LiThom}. These works explain why logarithmic determinants behave additively and why Mahler measure is a natural quantity in lattice and dynamical problems.

The Mahler-length theorem of \cite{SACII} supplies the arithmetic length used in the SAC realization statement, Theorem~\ref{thm:main}. The classical finite-window statement, Theorem~\ref{finite:main}, uses no SAC input and obtains its lower cost directly from the norm-one completion of Lemma~\ref{finite:completion}. Neither the determinant calculation nor the use of Minkowski's second theorem is claimed as new. The variational principle adds exact denominator-constrained attainment in both formulations: the content threshold, the cost at that threshold, and the entire interval of closed intermediate budgets are determined. The entropy and determinant identities alone do not supply the integral representatives, the lowest-jet control, the bounded-rank denominator repair, or the exact primary-budget matrix repair needed to attain these costs.

The proof also identifies several necessary boundaries of the result. In the SAC formulation, the approximate inverses range over the full one-axis integral support ring after ordinary rationalization. Restricting them to commuting Laurent-polynomial approximants is a different optimization problem. Both formulations use total rank, with normalization $1/n$ in the finite windows; dividing additionally by the matrix size changes the result. Finite determinant costs cannot be replaced by their limits before the budget inequality is imposed. In the SAC construction, the actual shift is essential: the boundary corrections are explicitly included after every repair that can change the error support.

Two extensions remain open in the present argument. The first is a multivariable analogue for matrices over $\Z[t_1^{\pm1},\ldots,t_d^{\pm1}]$. The one-variable proof uses both primary decomposition over $\Q[t]$ and finite-dimensional congruence lattices controlled by a number-field norm and its jets. A multivariable replacement must control several boundary directions without losing the optimal rank-radius product. The second is an analogous principle for arbitrary integral arrows in synthetic arithmetic cohomology. Such a statement would need an intrinsic substitute for the Laurent determinant and a construction realizing the corresponding lower bound. Neither extension is asserted in Theorems~\ref{thm:main} and \ref{finite:main}.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\end{document}